\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={The Barnes-Wall lattices are the only lattices of rank at least 2 with a spanning 2-group P(X\#, X)},pdfauthor={Yan Ru Pei},pdfkeywords={Barnes-Wall lattices, lattice isomorphism problem, extraspecial 2-groups, Clifford group, maximal orders, quantum algorithms}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Pg}{\mathrm P}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rt}{\sqrt2}

\title{The Barnes--Wall lattices are the only lattices of rank at least $2$ with a spanning $2$-group $\Pg(X^\sharp,X)$}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24705046}{DOI 10.5281/zenodo.24705046}}}

\begin{document}
\maketitle

\begin{abstract}
A recent paper in Anthropic's formal-mathematics release attaches to every integral lattice $X$ the normal $2$-subgroup $\Pg(X^\sharp,X)$ of its automorphism group formed by the isometries $h$ of the dual lattice $X^\sharp$ with $(h-1)X^\sharp\subseteq X$ and $(h-1)X\subseteq2X^\sharp$. It gives a quasi-polynomial-time quantum algorithm that computes all isometries from $X$ to a given lattice whenever the elements of $\Pg(X^\sharp,X)$ span $\End X_\Q$, and notes that the Barnes--Wall lattices of rank $4^j$, suitably scaled, are the only lattices known to satisfy this hypothesis. We show that there are no others: for an integral lattice $X$ of rank $n\ge2$, the elements of $\Pg(X^\sharp,X)$ span $\End X_\Q$ if and only if $n=4^j$ with $j\ge1$ and $X$ is isometric to the Barnes--Wall lattice of rank $4^j$ scaled so that $X^\sharp/X\cong\F_2^{n/2}$. More generally, for a lattice $L$ with $X^\sharp\subseteq L\subseteq X_\Q$, the group $\Pg(L,X)$ of the isometries $h$ of $L$ with $(h-1)L\subseteq X$ and $(h-1)X\subseteq2L$ acts absolutely irreducibly if and only if the pair $(X,L)$ is isometric to a Barnes--Wall pair $(L_l,L_l')$ of rank $2^l$, $l\ge1$, with the form scaled by $2^{-\lceil l/2\rceil}$. The proof combines the structure theorem of that paper ($\Pg(L,X)$ is then extraspecial of order $2n^2$), the Frobenius--Schur indicator, and the maximal-order argument of Nebe, Rains and Sloane: the congruences defining $\Pg(L,X)$ make $X+\rt L$ a module over the maximal order $\End_{\Z[\rt]}(M_l)\cong M_n(\Z[\rt])$ of the balanced Barnes--Wall lattice $M_l$, hence a multiple of $M_l$.
\end{abstract}

\section{Results}\label{sec:results}

We use the conventions of \cite{ant26}. A lattice is a finitely generated subgroup $X$ of a positive definite quadratic space $X_\Q$ over $\Q$ that spans it \cite[p.~15]{ant26}; its form is $b$, and $X$ is integral if $b(X,X)\subseteq\Z$. The dual lattice is $X^\sharp=\{y\in X_\Q:b(y,X)\subseteq\Z\}$, and $O(L)$ is the group of isometries $h$ of $L_\Q$ with $hL=L$ \cite[p.~22]{ant26}. For a pair $X\subseteq L$ of lattices of the same rank,
\[
\Pg(L,X)=\{h\in O(L):(h-1)L\subseteq X,\ (h-1)X\subseteq 2L\}
\]
\cite[Definition~31.6]{ant26}. A group of linear automorphisms of a finite-dimensional $\Q$-vector space $V\ne0$ acts \emph{absolutely irreducibly} if its elements span $\End V$ \cite[Definition~41.1]{ant26}.

For an integral lattice $X$ of rank $n\ge2$, $\Pg(X^\sharp,X)$ is a normal $2$-subgroup of $O(X)$ \cite[Theorem~31.7(a)]{ant26}. If its elements span $\End X_\Q$, a quantum algorithm, given Gram matrices of $X$ and of a lattice $X'$ and a number $0<\varepsilon\le1/2$, returns isometries $X\to X'$ within the quasi-polynomial bound $T_n(n,\beta)=n^{4\log n}\beta^{C_3}$ of \cite[(31.1)]{ant26}, where $\beta$ bounds the bit length of the input, and with probability at least $1-\varepsilon$ these are all the isometries \cite[Theorem~31.7(b)]{ant26}. This hypothesis holds for the Barnes--Wall lattices \cite{bw59} of rank $4^j\ge4$, ``scaled so that the discriminant group $X^\sharp/X$ is isomorphic to $\F_2^{n/2}$'' \cite[Theorem~31.7(c)]{ant26}, and \cite[Section~31.5, p.~200]{ant26} lists among the limitations of that paper that these are ``the only lattices known to us that satisfy the hypothesis of Theorem~31.7(b)''.

We use the Barnes--Wall lattices in the form of \cite[Definition~41.4]{ant26}, which follows \cite[Section~5, Lemma~5.2]{nrs01}. Let $l\ge1$, $n=2^l$, $R=\Z[\rt]$, $K=\Q(\rt)$, $v_1=(\rt,0)$, $v_2=(1,1)$, $M_1=Rv_1+Rv_2$, and let $M_l=M_1^{\otimes l}\subseteq K^n$, tensor products over $R$, be the balanced Barnes--Wall lattice. The Barnes--Wall lattices of rank $n$ are $L_l=M_l\cap\Q^n$ and $L_l'=\{x\in\Q^n:\rt x\in M_l\}$. Let $\langle\cdot,\cdot\rangle$ be the standard form, $\sigma_x=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, $\sigma_z=\bigl(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\bigr)$, let $E\cong2^{1+2l}_+$ be the extraspecial group generated by the $2l$ matrices $1\otimes\cdots\otimes\sigma\otimes\cdots\otimes1$ with $\sigma\in\{\sigma_x,\sigma_z\}$, and $J=\sigma_x\sigma_z\otimes1\otimes\cdots\otimes1$ \cite[Definition~41.4]{ant26}, \cite[Section~2, p.~3]{nrs01}. Put $\kappa=\lceil l/2\rceil$.

\begin{theorem}\label{thm:main}
Let $X$ be an integral lattice of rank $n\ge2$. The elements of $\Pg(X^\sharp,X)$ span $\End X_\Q$ if and only if $n=4^j$ for an integer $j\ge1$ and $X$ is isometric to $L_{2j}$ with the form $2^{-j}\langle\cdot,\cdot\rangle$. Up to isometry, this lattice is the Barnes--Wall lattice of rank $4^j$ scaled as in \cite[Theorem~31.7(c)]{ant26}.
\end{theorem}

So the hypothesis of \cite[Theorem~31.7(b)]{ant26} holds for exactly one isometry class in each rank $4^j$, $j\ge1$, and for none in other ranks $n\ge2$: part (b) of that theorem applies exactly to the lattices of part (c), which are the only such lattices, not only the only known ones.
Theorem~\ref{thm:main} is the case $L=X^\sharp$ of the following classification of the pairs to which the underlying algorithm \cite[Theorem~41.3(b)]{ant26} applies.

\begin{theorem}\label{thm:pairs}
Let $X$ be an integral lattice of rank $n\ge2$, and $L$ a lattice with $X^\sharp\subseteq L\subseteq X_\Q$. The group $\Pg(L,X)$ acts absolutely irreducibly on $X_\Q$ if and only if $n=2^l$ with $l\ge1$ and there is an isometry $\varphi$ of $L_l$, with the form $2^{-\kappa}\langle\cdot,\cdot\rangle$, onto $X$ whose linear extension to $\Q^n$ satisfies $\varphi L_l'=L$. In this case $\Pg(L,X)=\varphi E\varphi^{-1}$; if $l$ is even, then $L=X^\sharp$; if $l$ is odd, then $X=X^\sharp$ and $L=\frac12(1+\varphi J\varphi^{-1})X$.
\end{theorem}

For odd $l\ge3$ these are the pairs of \cite[Remark~41.7]{ant26}, and for $l=1$, $X\cong\Z^2$. So even with $L$ supplied, \cite[Theorem~41.3(b)]{ant26} applies only to Barnes--Wall lattices.

\section{Proofs}\label{sec:proofs}

Throughout, for a lattice $\Lambda\subseteq\Q^n$ let $\Lambda^*=\{y\in\Q^n:\langle y,\Lambda\rangle\subseteq\Z\}$; with the form $a\langle\cdot,\cdot\rangle$, $a>0$, the dual lattice is $\Lambda^\sharp=a^{-1}\Lambda^*$. Let $\tau$ be the automorphism $\rt\mapsto-\rt$ of $K$, applied coordinatewise on $K^n$, and $S=\frac12(1+J)$. We use the following facts from \cite[Lemma~41.5]{ant26} (pp.~242--243), valid for all $l\ge1$:
\begin{itemize}\setlength\itemsep{1pt}
\item[(F1)] $M_l=L_l\oplus\rt L_l'$ and $2L_l'\subseteq L_l\subseteq L_l'$, with $[L_l':L_l]=2^{n/2}$ (part (a)).
\item[(F2)] $(e-1)L_l'\subseteq L_l$ and $(e-1)L_l\subseteq2L_l'$ for all $e\in E$, and $(1+J)L_l=2L_l'$ (part (b)); moreover $(1+J)M_l=\rt M_l$ (proof of part (b)).
\item[(F3)] $L_l$ is integral with respect to $2^{-\kappa}\langle\cdot,\cdot\rangle$, and its dual with respect to this form is $L_l'$ if $l$ is even and $L_l$ if $l$ is odd (part (c)); equivalently, $L_l^*=2^{-\kappa}L_l'$ for even $l$ and $L_l^*=2^{-\kappa}L_l$ for odd $l$.
\item[(F4)] $|E|=2n^2$, the elements of $E$ span $\Q^{n\times n}$, and in the standard basis $(e_u)_{u\in\F_2^l}$ of $\Q^n$ the elements of $E$ are the $\pm\sigma_x^a\sigma_z^c$ with $\sigma_x^a\sigma_z^ce_u=(-1)^{c\cdot u}e_{u+a}$ (part (d) and its proof).
\end{itemize}
Comparing the components in $\Q^n$ and $\rt\Q^n$ in (F2) with (F1) gives $(1+J)L_l'=L_l$, so
\begin{equation}\label{eq:S}
SL_l=L_l',\qquad SL_l'=\tfrac12L_l,\qquad \langle Sx,Sy\rangle=\tfrac12\langle x,y\rangle,
\end{equation}
the last because $J^{\mathsf T}=-J$ and $J^2=-1$; thus $S$ is an isometry of $\Q^n$ with the form $a\langle\cdot,\cdot\rangle$ onto $\Q^n$ with the form $2a\langle\cdot,\cdot\rangle$, as in \cite[proof of Theorem~31.7, p.~243]{ant26}.

\begin{lemma}[Barnes--Wall pairs]\label{lem:bw}
Let $l\ge1$ and give $\Q^n$ the form $2^{-\kappa}\langle\cdot,\cdot\rangle$. Then $L_l$ is integral, $L_l^\sharp\subseteq L_l'$, and $\Pg(L_l',L_l)=E$; in particular $\Pg(L_l',L_l)$ acts absolutely irreducibly. If $l$ is even, $L_l^\sharp=L_l'$ and $\Pg(L_l^\sharp,L_l)=E$.
\end{lemma}

\begin{proof}
Integrality and $L_l^\sharp$ are (F3); $L_l^\sharp\subseteq L_l'$ by (F1). The elements of $E$ are signed permutation matrices, hence isometries, and by (F2) each $e\in E$ satisfies $(e-1)L_l'\subseteq L_l\subseteq L_l'$, so $eL_l'=L_l'$ and $e\in\Pg(L_l',L_l)$. By (F4) the group $\Pg(L_l',L_l)$ acts absolutely irreducibly, so by \cite[Proposition~41.2(b)]{ant26} its order is $2n^2=|E|$. For $l\ge2$ this is \cite[Corollary~41.6]{ant26}.
\end{proof}

\begin{lemma}[The type of $\Pg(L,X)$]\label{lem:type}
Let $X\subseteq L$ be a pair of rank $n\ge2$ such that $\Pg=\Pg(L,X)$ acts absolutely irreducibly on $X_\Q$. Then $n=2^l$ with $l\ge1$, and there are a $\Q$-linear bijection $T:X_\Q\to\Q^n$ and a rational number $a>0$ such that $T\Pg T^{-1}=E$ and $b(x,y)=a\langle Tx,Ty\rangle$ for all $x,y\in X_\Q$.
\end{lemma}

\begin{proof}
By \cite[Proposition~41.2(b)]{ant26}, $\Pg$ is an extraspecial $2$-group of order $2n^2$ with centre $\{\pm1\}$, and by \cite[proof of Proposition~41.2(b), Step~4]{ant26} every $g\in\Pg\setminus\{\pm1\}$ has trace $0$. An extraspecial $2$-group has order $2^{1+2l}$ for some $l\ge1$ and is isomorphic to one of the central products $2^{1+2l}_+=D_8^{\circ l}$ and $2^{1+2l}_-=Q_8\circ D_8^{\circ(l-1)}$ of dihedral and quaternion groups of order $8$ \cite[Theorem~5.5.2]{gor80}; the two are not isomorphic, as the count $s$ below shows. Hence $n=2^l$.

\emph{The type.} Let $\chi$ be the character of $\Pg$ on $X_\C=X_\Q\otimes\C$. By the Frobenius--Schur theorem \cite[Section~13.2]{ser77}, $|\Pg|^{-1}\sum_{g\in\Pg}\chi(g^2)$ is the dimension of the space of $\Pg$-invariant symmetric bilinear forms on $X_\C$ minus that of the alternating ones. These dimensions are the same over $\Q$, as the invariance conditions are linear equations with rational coefficients. Over $\Q$, a $\Pg$-invariant bilinear form is $(x,y)\mapsto b(Ax,y)$ with $A$ commuting with $\Pg$, and only the scalars commute with $\Pg$ \cite[the remark after Definition~41.1]{ant26}; so the invariant forms are the multiples of $b$, which is symmetric, and the indicator is $1$. On the other hand, every square in $\Pg$ is $\pm1$ \cite[proof of Proposition~41.2(b), Step~4]{ant26}, and $\chi(\pm1)=\pm n$, so $\sum_g\chi(g^2)=n\,s(\Pg)$, where $s(G)$ denotes the number of $g\in G$ with $g^2=1$ minus the number with $g^2=-1$. We have $s(D_8)=6-2=4$ and $s(Q_8)=2-6=-4$; and $s(G\circ H)=s(G)s(H)/2$ for a central product over the common central subgroup $\{\pm1\}$, since $(g,h)$ and $(-g,-h)$ have the same image and the same square. Hence $s(2^{1+2l}_\pm)=\pm2^{l+1}=\pm2n$, and the indicator of $2^{1+2l}_\pm$ is $\pm2n^2/|\Pg|=\pm1$. So $\Pg\cong2^{1+2l}_+$.

\emph{Conjugation.} The group $E$ is also isomorphic to $2^{1+2l}_+$ \cite[Section~2, p.~3]{nrs01}; fix an isomorphism $\psi:\Pg\to E$. It maps $-1$ to $-1$, the only nontrivial central element. By (F4), $\Tr\psi(g)=0$ unless $\psi(g)=\pm1$: a matrix $\pm\sigma_x^a\sigma_z^c$ has zero diagonal if $a\ne0$, and trace $\pm\sum_u(-1)^{c\cdot u}=0$ if $a=0\ne c$. Hence $\Tr\psi(g)=\Tr g$ for all $g\in\Pg$. The representations $g\mapsto g$ on $X_\C$ and $g\mapsto\psi(g)$ on $\C^n$ are irreducible with the same character, hence isomorphic, and by Schur's lemma the space of linear maps $T$ with $Tg=\psi(g)T$ for all $g\in\Pg$ has dimension $1$ over $\C$, hence over $\Q$. A nonzero such $T:X_\Q\to\Q^n$ is injective, as its kernel is $\Pg$-invariant (compare \cite[proof of Theorem~41.3(b)]{ant26}), hence bijective, and $T\Pg T^{-1}=E$. The form $(x,y)\mapsto b(T^{-1}x,T^{-1}y)$ on $\Q^n$ is $E$-invariant; so is $\langle\cdot,\cdot\rangle$, and only the scalars commute with $E$ by (F4); hence the first form is $a\langle\cdot,\cdot\rangle$ for some rational $a>0$.
\end{proof}

\begin{lemma}[The balanced lattice]\label{lem:balanced}
Let $X\subseteq L$ be lattices of rank $n=2^l$ in $\Q^n$, $l\ge1$, with the form $a\langle\cdot,\cdot\rangle$ for some $a>0$, such that $E\subseteq\Pg(L,X)$. Then there is a rational number $c>0$ such that $(X,L)=(cL_l,cL_l')$ or $(X,L)=(2cL_l',cL_l)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the module $M$.} As $-1\in\Pg(L,X)$, Definition~31.6 of \cite{ant26} gives $2L\subseteq X$. Put $M=X+\rt L\subseteq K^n$. As $\rt M=2L+\rt X\subseteq M$, $M$ is an $R$-module; it is finitely generated and spans $K^n$. As $K^n=\Q^n\oplus\rt\Q^n$, we have $M=X\oplus\rt L$, so $M\cap\Q^n=X$, $\{y\in\Q^n:\rt y\in M\}=L$ and $\tau(M)=M$. For $g\in\mathrm{GL}_n(\Q)$, $(g-1)M\subseteq\rt M=2L\oplus\rt X$ holds if and only if $(g-1)X\subseteq2L$ and $(g-1)L\subseteq X$. In particular $(e-1)M\subseteq\rt M$ for all $e\in E$. (In \cite[proof of Lemma~41.5(b)]{ant26} the congruences (F2) are derived in the same way from $(e-1)M_l\subseteq\rt M_l$.)

\emph{Step 2: the maximal order.} The vectors $v_s=v_{s_1}\otimes\cdots\otimes v_{s_l}$, $s\in\{1,2\}^l$, form an $R$-basis of $M_l$ and a $K$-basis of $K^n$; let $E_{st}$ be the matrix units with respect to this basis. For $l=1$, put $\alpha_x=(\sigma_x-1)/\rt$ and $\alpha_z=(\sigma_z-1)/\rt$. Then
\[
\alpha_xv_1=-\rt v_1+v_2,\quad \alpha_xv_2=0,\quad \alpha_zv_1=0,\quad \alpha_zv_2=v_1-\rt v_2,
\]
and one checks on $v_1,v_2$ that
\[
E_{11}=-\alpha_z\alpha_x-\rt\,\alpha_x,\quad E_{21}=\alpha_x+\rt E_{11},\quad E_{22}=1-E_{11},\quad E_{12}=\alpha_z+\rt E_{22}.
\]
So $1$, $\alpha_x$ and $\alpha_z$ generate $\End_R(M_1)=M_2(R)$ as an $R$-algebra. For a generator $e=1\otimes\cdots\otimes\sigma\otimes\cdots\otimes1$ of $E$, with $\sigma$ in the $i$-th factor, $(e-1)/\rt$ is $1\otimes\cdots\otimes\alpha_\sigma\otimes\cdots\otimes1$; so the $R$-algebra $\Lambda$ generated by $1$ and these maps contains $1\otimes\cdots\otimes E_{pq}\otimes\cdots\otimes1$ for every factor, and hence all $E_{st}$, that is, $\Lambda=M_n(R)$ in the basis $(v_s)$. By Step~1, $\Lambda M\subseteq M$. Fix an index $s_0$ and let $\mathfrak a$ be the set of $v_{s_0}$-coordinates of the elements of $M$, a nonzero finitely generated $R$-submodule of $K$, that is, a fractional ideal; then $E_{s_0s_0}M=\mathfrak av_{s_0}$. For every $s$, $E_{ss}M=E_{ss_0}E_{s_0s_0}E_{s_0s}M\subseteq E_{ss_0}\mathfrak av_{s_0}=\mathfrak av_s=E_{ss_0}E_{s_0s_0}M\subseteq M$. Hence $M=\sum_sE_{ss}M=\bigoplus_s\mathfrak av_s=\mathfrak aM_l$. This follows the step of \cite[proof of Theorem~5.6, p.~16]{nrs01} in which, by \cite[Lemma~5.4]{nrs01} (for $m\ge2$), the lattices invariant under the $\Z$-span of the real Clifford group are shown to be of the form $I\otimes M_m$ for a fractional ideal $I$ of the ring of integers considered there; here the congruences of Definition~31.6 supply the order directly.

\emph{Step 3: Galois stability.} The ring $R$ is a principal ideal domain (it is norm-Euclidean, as $|x^2-2y^2|\le\frac12$ for $|x|,|y|\le\frac12$). So $\mathfrak a=\alpha R$ and $M=\alpha M_l$. By (F1), $\tau(M_l)=M_l$, so $\tau(\alpha)M_l=\tau(M)=M=\alpha M_l$, and comparing $v_{s_0}$-coordinates, $\tau(\alpha)R=\alpha R$. The only prime ramified in $K$ is $2$, with $2R=(\rt R)^2$, and every odd prime $p$ is either prime in $R$ or $pR=\mathfrak p\,\tau(\mathfrak p)$ with $\mathfrak p\ne\tau(\mathfrak p)$. Comparing the prime factorizations of $\alpha R$ and $\tau(\alpha R)$ gives $\alpha R=c\,\rt^{\,k}R$ with $c\in\Q_{>0}$ and $k\in\{0,1\}$, so $\alpha=uc\rt^{\,k}$ with $u\in R^\times$, and $M=c\rt^{\,k}M_l$ as $uM_l=M_l$. By (F1), $cM_l=cL_l\oplus\rt\,cL_l'$ and $c\rt M_l=2cL_l'\oplus\rt\,cL_l$; comparing with $M=X\oplus\rt L$ gives the two cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
\emph{If.} Let $\varphi$ be as stated. By Lemma~\ref{lem:bw}, $\Pg(L_l',L_l)=E$ for the form $2^{-\kappa}\langle\cdot,\cdot\rangle$, and $\varphi$ carries this pair to $(X,L)$; so $\Pg(L,X)=\varphi E\varphi^{-1}$, which acts absolutely irreducibly by (F4).

\emph{Only if.} Let $\Pg(L,X)$ act absolutely irreducibly. As $X$ is integral, $X\subseteq X^\sharp\subseteq L$, so $X\subseteq L$ is a pair of rank $n$, and Lemma~\ref{lem:type} gives $l$, $T$ and $a$. As $T$ is an isometry of $X_\Q$ onto $\Q^n$ with the form $a\langle\cdot,\cdot\rangle$, it maps $X^\sharp$ onto $(TX)^\sharp$ and $\Pg(L,X)$ onto $\Pg(TL,TX)=T\Pg(L,X)T^{-1}=E$. Replacing $X$, $L$ and $b$ by $TX$, $TL$ and $a\langle\cdot,\cdot\rangle$, we may assume that $X,L\subseteq\Q^n$ and $\Pg(L,X)=E$. By Lemma~\ref{lem:balanced}, $(X,L)=(cL_l,cL_l')$ or $(X,L)=(2cL_l',cL_l)$. In the second case $S$ maps $(X,L)$ onto $(cL_l,cL_l')$ by \eqref{eq:S}, and it is an isometry onto $\Q^n$ with the form $2a\langle\cdot,\cdot\rangle$. Composing with $x\mapsto c^{-1}x$, we obtain in both cases an isometry $\varphi^{-1}$ of $X$ onto $L_l$ with the form $s\langle\cdot,\cdot\rangle$, where $s=ac^2$ or $s=2ac^2$, that maps $L$ onto $L_l'$. Isometries preserve integrality and duals, so with respect to $s\langle\cdot,\cdot\rangle$ the lattice $L_l$ is integral and $L_l^\sharp\subseteq L_l'$.

It remains to show $s=2^{-\kappa}$. By (F3), $L_l^\sharp=s^{-1}L_l^*=tD$ with $t=2^{-\kappa}/s$, where $D=L_l'$ if $l$ is even and $D=L_l$ if $l$ is odd. If a rational number $r>0$ and a lattice $\Lambda$ satisfy $r\Lambda\subseteq\Lambda$, then $r^k\Lambda\subseteq\Lambda$ for all $k\ge1$, so $r$ is an integer. Let $l$ be even. Then $tL_l'\subseteq L_l'$ makes $t$ an integer, and $2L_l'\subseteq L_l\subseteq tL_l'$ by (F1) makes $2/t$ an integer; if $t=2$, then $L_l\subseteq2L_l'\subseteq L_l$, which contradicts $[L_l':L_l]=2^{n/2}<2^n=[L_l':2L_l']$. So $t=1$. Let $l$ be odd. Then $L_l\subseteq tL_l$ makes $m=1/t$ an integer, and $tL_l\subseteq L_l'$ gives $2L_l'\subseteq L_l\subseteq mL_l'$, so $m\in\{1,2\}$, and $m=2$ is excluded as before. So $t=1$ in both cases, $s=2^{-\kappa}$, and $\varphi$ is an isometry as stated.

The remaining assertions follow from Lemma~\ref{lem:bw}, transported by $\varphi$: $\Pg(L,X)=\varphi E\varphi^{-1}$; for even $l$, $L=\varphi L_l'=\varphi(L_l^\sharp)=X^\sharp$; for odd $l$, $X^\sharp=\varphi(L_l^\sharp)=X$ by (F3), and $L=\varphi SL_l=\frac12(1+\varphi J\varphi^{-1})X$ by \eqref{eq:S}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $X$ is isometric to $L_{2j}$ with the form $2^{-j}\langle\cdot,\cdot\rangle$, then $\Pg(X^\sharp,X)$ is conjugate to $\Pg(L_{2j}^\sharp,L_{2j})=E$ by Lemma~\ref{lem:bw}, and its elements span $\End X_\Q$ by (F4). Conversely, if they span, Theorem~\ref{thm:pairs} with $L=X^\sharp$ gives $l$ and $\varphi$ with $X^\sharp=\varphi L_l'$. If $l$ were odd, then $X^\sharp=X=\varphi L_l\ne\varphi L_l'$ by Theorem~\ref{thm:pairs} and (F1). So $l=2j$ with $j\ge1$, $n=4^j$, and $\kappa=j$. For the last assertion: with the form $2^{-j}\langle\cdot,\cdot\rangle$, $L_{2j}^\sharp/L_{2j}=L_{2j}'/L_{2j}$ has order $2^{n/2}$ and exponent $2$ by (F1) and (F3), so it is isomorphic to $\F_2^{n/2}$; the order of the discriminant group determines the scaling, and the lattice $L_{2j}'$ in its scaling of \cite[Theorem~31.7(c)]{ant26} is isometric to this one by \eqref{eq:S} \cite[proof of Theorem~31.7, p.~243]{ant26}.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Known characterizations]
Nebe, Rains and Sloane show that $\mathrm{Aut}(M_m)$ is the real Clifford group, the normalizer of $E$ \cite[Definition~2.1, Proposition~5.3]{nrs01}, a maximal finite subgroup of $\mathrm{GL}(2^m,\R)$ for $m\ge2$ \cite[Theorem~5.6]{nrs01}; in his uniqueness approach to the Barnes--Wall lattices, Griess proves that for $d\ge2$ an integral even lattice of rank $2^d$ whose automorphism group contains a group $2^{1+2d}_+\Omega^+(2d,2)$ is unique up to scaled isometry \cite[Corollary~3.6]{gri05}. Theorem~\ref{thm:pairs} uses only $E$ and the congruences of \cite[Definition~31.6]{ant26}.
\end{remark}

\begin{remark}[Open questions; nothing is claimed about them]
\begin{itemize}
\item[(a)] Barnes--Wall lattices of rank $2\cdot4^j$ given without the complex structure $J$ \cite[Section~31.5, pp.~199--200]{ant26}. By Theorem~\ref{thm:main}, $\Pg(X^\sharp,X)$, the principal congruence subgroup of level $2$ of $O(X)$ in the unimodular scaling \cite[p.~194]{ant26}, does not span $\End X_\Q$; by Theorem~\ref{thm:pairs}, the only lattices $L$ that \cite[Theorem~41.3(b)]{ant26} can use are the $\frac12(1+\varphi J\varphi^{-1})X$ of \cite[Remark~41.7]{ant26}. Computing one from $X$ alone within the bounds of \cite{ant26} is the limitation stated there.
\item[(b)] Irreducible but not absolutely irreducible actions, which \cite[Proposition~41.2(b) and Theorem~41.3(b)]{ant26} exclude; the commutant is then a division algebra larger than $\Q$. Which lattices $X$ have $\Pg(X^\sharp,X)$ of this kind, and whether an analogue of \cite[Theorem~41.3(b)]{ant26} holds for them, we have not examined.
\end{itemize}
\end{remark}

\paragraph{Credits.} The groups $\Pg(L,X)$, their structure, the algorithms of \cite[Theorems~31.7 and~41.3]{ant26}, the facts (F1)--(F4) and the map $S$ are from \cite{ant26}, a paper in Anthropic's formal-mathematics release whose results, according to the release, were found by an AI model. The construction of the Barnes--Wall lattices \cite{bw59} from $M_1^{\otimes l}$ and the maximal-order step are due to Nebe, Rains and Sloane \cite[Section~5]{nrs01}. This note only combines these results with standard facts \cite{gor80,ser77}.


{\small
\begin{thebibliography}{99}
\bibitem{ant26}
Anthropic (Claude).
\newblock Galactic quasi-polynomial quantum algorithms for integral and module lattices.
\newblock Anthropic formal-math release, \texttt{lattices/} paper 1, November 2026, \url{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}.

\bibitem{bw59}
E.~S.~Barnes and G.~E.~Wall.
\newblock Some extreme forms defined in terms of Abelian groups.
\newblock {\em J.\ Austral.\ Math.\ Soc.}, 1(1):47--63, 1959.

\bibitem{gor80}
D.~Gorenstein.
\newblock {\em Finite Groups}.
\newblock Chelsea Publishing Co., New York, second edition, 1980.

\bibitem{gri05}
R.~L.~Griess, Jr.
\newblock Pieces of $2^d$: existence and uniqueness for Barnes--Wall and Ypsilanti lattices.
\newblock {\em Adv.\ Math.}, 196(1):147--192, 2005; corrections in {\em Adv.\ Math.}, 211(2):819--824, 2007. Numbering as in arXiv:math/0403480v1.

\bibitem{nrs01}
G.~Nebe, E.~M.~Rains, and N.~J.~A.~Sloane.
\newblock The invariants of the Clifford groups.
\newblock {\em Des.\ Codes Cryptogr.}, 24(1):99--122, 2001. Page numbers as in arXiv:math/0001038v2.

\bibitem{ser77}
J.-P.~Serre.
\newblock {\em Linear Representations of Finite Groups}, volume~42 of {\em Graduate Texts in Mathematics}.
\newblock Springer-Verlag, New York, 1977.
\end{thebibliography}
}
\end{document}